\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{enumitem}
\usepackage[bookmarksnumbered=true,colorlinks=true,linkcolor=deepblue,citecolor=deepblue,urlcolor=deepblue]{hyperref}
\definecolor{deepblue}{RGB}{18,66,111}
\definecolor{edgeblue}{RGB}{0,101,113}

\newcommand{\contributor}{Hongyu Wang and Hongtai Chen}
\hypersetup{pdftitle={A Ramsey lower bound for a five-cycle versus a clique},
  pdfauthor={\contributor},pdfsubject={Extremal graph theory}}
\setlist[enumerate]{label=\textup{(\roman*)},itemsep=2pt,topsep=4pt,leftmargin=2em}
\setlist[itemize]{itemsep=2pt,topsep=4pt,leftmargin=1.6em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\ee}{\mathrm e}
\newcommand{\bin}[2]{\binom{#1}{#2}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ff}{\mathbb F}
\newcommand{\Sy}{\operatorname{Sym}}
\newcommand{\cI}{\mathcal I}
\newcommand{\cX}{\mathcal X}

\title{A Ramsey lower bound for a five-cycle versus a clique}
\author{\contributor}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\scshape\color{edgeblue} Combinatorics\par}
\vspace{10pt}
{\LARGE\bfseries A Ramsey lower bound for a five-cycle\\[4pt]versus a clique\par}
\ifx\contributor\empty\else\vspace{9pt}{\large\contributor\par}\fi
\vspace{6pt}
{\color{edgeblue}\rule{35mm}{0.55pt}\par}
\end{center}
\begin{abstract}
We prove that $r(C_5,K_t)\ge t^{3/2}\exp(-C(\log\log t)^3)$ for an absolute constant $C>0$ and all sufficiently large $t$. We construct graphs of order $n$ with no triangles or five-cycles and independence number at most $n^{2/3}\exp(O((\log\log n)^3))$. The construction extends the method of Ma, Mubayi and Yang. Polynomial line integrals force cancellation in short closed walks. A single linear map tests all pairs of labels with sufficiently small atom probabilities. Adding coordinates in batches then permits the translation group to grow at each scale.
\end{abstract}

\section{The bound and the construction}

All graphs are finite, simple and undirected. A cycle need not be induced. Write $\alpha(G)$ for the largest size of a set of pairwise nonadjacent vertices of $G$. Thus $r(C_5,K_t)$ is the least $n$ for which every graph on $n$ vertices contains a five-cycle or has $\alpha(G)\ge t$. All logarithms are natural unless a base is specified.

\begin{theorem}\label{th:ramsey}
There are constants $C>0$ and $t_0\in\mathbb N$ such that for every integer $t\ge t_0$,
\[
 r(C_5,K_t)\ \ge\ t^{3/2}\exp\!\bigl(-C(\log\log t)^3\bigr).
\]
\end{theorem}

Ma, Mubayi and Yang~\cite[Theorem~1.1]{MMY} give a strongly explicit construction with lower bound
$t^{3/2}\exp(-O((\log t)^{2/3}(\log\log t)^{1/3}))$ in the five-cycle case.
Theorem~\ref{th:ramsey} reduces the exponent in the loss factor, since
$(\log\log t)^3=o((\log t)^{2/3}(\log\log t)^{1/3})$.
We use a probabilistic choice of linear maps. The upper bound
$O(t^{3/2}/\sqrt{\log t})$ of Caro, Li, Rousseau and Zhang~\cite[Theorem~5]{CLRZ}
leaves a gap in the loss factor.

\begin{theorem}\label{th:upper}
For some absolute $A>0$ and every sufficiently large integer $n$ there is an $n$-vertex graph $G$ with no cycle of length three or five and
\[
 \alpha(G)\le n^{2/3}\exp\!\bigl(A(\log\log n)^3\bigr).
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:ramsey} from Theorem~\ref{th:upper}]
Put $E(x)=(\log\log x)^3$, choose $C>12A$ and take
\[
 B_t=t^{3/2}\exp(-CE(t)),\qquad n=\lfloor B_t\rfloor.
\]
Since $E(t)=o(\log t)$, we have $t\le n\le t^{3/2}$ for all sufficiently large $t$.
Then $\log\log n\le\log\log t+\log(3/2)\le2\log\log t$.
For the graph furnished by Theorem~\ref{th:upper},
\[
 \log\alpha(G)\le\tfrac23\log n+AE(n)
 \le\log t-\bigl(\tfrac23 C-8A\bigr)E(t)<\log t .
\]
Thus $r(C_5,K_t)>n$. Integrality gives $r(C_5,K_t)\ge n+1>B_t$.
\end{proof}

\paragraph{How the proof works.}
We follow the lifting and projection method of Ma, Mubayi and Yang~\cite{MMY}.
Each new coordinate multiplies the order by $q^{3d+Z}$, but projecting an independent set back through it costs only $3q^{2d+Z}$. The leading powers give the ratio $2/3$. There are two difficulties. A closed walk could mix directions, and projecting onto an old graph could merge too many points.

Sections~\ref{sec:filter} and~\ref{sec:lines} address the first difficulty. We record integrals along each step. A short closed walk using too many directions would force a forbidden integral to vanish. The second difficulty requires a bound on each orbit of a translation group. We prove it for sets that remain independent after a list of edge tests in Section~\ref{sec:base}. Sections~\ref{sec:proj} and~\ref{sec:batch} use this bound to control collisions and to double the dimension of the translation group after each complete batch. Section~\ref{sec:finish} accounts for the error over all scales.

Throughout the construction $k=3$ and $r=2k=6$. We keep $k$ in the formulas to indicate the role of the walk length $2k-1$. The \emph{odd girth} of a graph is the length of its shortest odd cycle, or infinity for a bipartite graph. A graph has odd girth at least seven if and only if every closed walk of length at most five is even. Indeed, any odd closed walk contains an odd cycle of at most its length, by splitting at repeated vertices.

\section{A test for pairs of labels}\label{sec:filter}

We use a field $\ff_q$ of characteristic strictly greater than $2m$, where $m$ is a positive integer. For an $\ff_q$-space $W$, write $\Sy^j W$ for the degree-$j$ part of its symmetric algebra. We write products in that algebra without tensor symbols. Thus $x^j\in\Sy^j W$, and a linear functional on this space gives a homogeneous polynomial in $x$. In the range $j\le2m$, a nonzero functional gives a nonzero polynomial, since every multinomial coefficient of total degree $j$ is nonzero in the field.

Choose positive integers $\nu,s$ and set
\[
 N=2m,\quad h=2\nu+k+10,\qquad z=2k+8,\qquad s\le\bin{\nu+m-1}{m}.
\]
Here $N$ denotes the degree of the test. It is independent of the order of the graph in a particular stage. Suppose $0<\delta<1/4$ and $d$ is a positive integer with
\begin{equation}\label{eq:testpar}
 q\ge \max\{N^2,10^4s(m+1)/\delta\},\qquad \delta s\ge 100k(d+1).
\end{equation}
Take $W=\ff_q^d$.

For each intercept vector $a=(a_0,\ldots,a_{k-2})\in W^{k-1}$ consider a list of at most $q^{2k+2}$ tests, fixed in advance. A test is a function $T:W\times W\to\Sy^N W$ given by a homogeneous polynomial of degree $N$ in $x,y$ and the entries of $a$, evaluated in the symmetric algebra. We require that after formally setting $a=0$ the coefficient of $x^m y^m$ is nonzero. The list may depend on $a$. For the formal substitution the scalar coefficients of each test in that list are held fixed. There is one list per intercept vector. Extra tests with the arguments interchanged may be included within the stated limit.

\begin{lemma}\label{lem:test}
For every fixed system of lists, there is a single linear map $F_d:\Sy^N W\to\ff_q^z$ with the following property for every $a\in W^{k-1}$. For independent $W$-valued random variables $X,Y$, each of whose atoms has mass at most $q^{-h}$,
\[
 \Prob\big(F_d(T(X,Y))=0\text{ for some test in the list for }a\big)<\delta.
\]
\end{lemma}

\begin{proof}
Fix a candidate linear map $F_d$. For fixed $a$ call a pair $(x,y)$ bad if any test in its list vanishes under $F_d$. If $d<h$ the atom condition is impossible and the lemma is vacuous. Otherwise we first show that any bad relation of density at least $\delta$ for the two distributions gives a small witness consisting of many linearly independent tests.

\paragraph{A projection and two fibres.}
Pass to $W/\langle a_0,\ldots,a_{k-2}\rangle$. Each projected distribution has maximum mass at most $q^{k-1-h}$. Take a random linear map from this quotient to $A\oplus B$, where $A$ and $B$ both have dimension $\nu+1$. If a distribution on the quotient has masses $p_v$, then the expected sum of squares of its image masses is at most
\[
 q^{-2\nu-2}+\sum_v p_v^2.
\]
Indeed distinct points collide with probability $q^{-2\nu-2}$. By Cauchy--Schwarz the expected total variation distance of the image from uniform is at most
$\tfrac12(q^{2\nu+2}\sum_v p_v^2)^{1/2}\le\tfrac12 q^{-4}$.
We may fix a common projection $\pi:W\to A\oplus B$ killing all entries of $a$ for which the sum of the two distances is at most $q^{-4}$.

Write $\pi X=(X_A,X_B)$ and $\pi Y=(Y_A,Y_B)$. The average, over $X_B$, of the distance of the conditional law of $X_A$ from uniform is at most twice the distance of the joint law from uniform. This follows by comparing the joint law first with the uniform product and then with uniform on $A$ times the actual marginal on $B$. The same holds with the roles reversed for $Y$. The total probability of conditioning values for which either distance exceeds $1/q$ is at most $2q^{-3}<\delta/2$ by~\eqref{eq:testpar}. Thus we may condition on
\[
 X_B=b_0,\qquad Y_A=a_*
\]
so that both conditional distances are at most $1/q$ and the conditional bad density is at least $\delta/2$. The two original variables remain independent under this conditioning.

Project $A$ onto a $\nu$-space $A'$ killing $a_*$, and $B$ onto a $\nu$-space $B'$ killing $b_0$. These maps can be chosen even if one of the vectors is zero. Denote the composite map on $W$ by $\psi$. Now $\psi X$ lies in $A'$ and $\psi Y$ in $B'$, with each conditional law within $1/q$ of uniform on its own space.

\paragraph{Independent evaluations.}
Sample $s$ points $x_1,\ldots,x_s$ and $s$ points $y_1,\ldots,y_s$ independently from the respective conditional distributions on $W$. Except with probability at most $2s(m+1)/q$, the vectors $(\psi x_i)^m$ are linearly independent in $\Sy^m A'$ and the vectors $(\psi y_j)^m$ are linearly independent in $\Sy^m B'$. In fact each space has dimension at least $s$. Until the span is full there is a nonzero linear functional vanishing on it. Its polynomial of degree $m$ vanishes with probability at most $m/q$ under uniform measure and at most $(m+1)/q$ here. The polynomial bound follows by induction on the number of variables, separating the leading coefficient in the last variable.

The expected number of bad pairs among the $s^2$ positions is at least $\delta s^2/2$. The probability of failure of independence is at most $\delta/5000$ by~\eqref{eq:testpar}. Discarding these outcomes costs at most $\delta s^2/5000$ in expectation, so there is an outcome with both independence conditions and at least $\delta s^2/4$ bad positions. For every one of those positions choose a vanishing test $T_{ij}$. Project its tensor by $\psi$ and then take the bidegree $(m,m)$ component in
\[
 \Sy^{2m}(A'\oplus B')=
 \bigoplus_{j=0}^{2m}\Sy^j A'\otimes\Sy^{2m-j}B'.
\]
The result is a nonzero scalar multiple of $(\psi x_i)^m\otimes(\psi y_j)^m$. In particular the chosen test tensors are linearly independent in $\Sy^N W$ regardless of the choices made at the different positions.

\paragraph{Counting witnesses.}
Choose $F_d$ uniformly among all linear maps to $\ff_q^z$. Put $w=\lceil\delta s^2/4\rceil$. A specified independent set of $w$ test tensors is sent to zero with probability $q^{-zw}$. There are at most
\[
 q^{d(2s+k-1)}\bin{s^2}{w}q^{(2k+2)w}
\]
choices of $a$, the two samples, $w$ positions, and their tests. We only need to count choices whose tensors are independent. The projection used to prove independence need not be counted. Since $\bin{s^2}{w}\le(4\ee/\delta)^w\le q^w$ and $d(2s+k-1)<w$, the union bound is less than $q^{(1+1+2k+2-z)w}=q^{-4w}<1$. A map with no witness works for all pairs of distributions, as required.
\end{proof}

\section{Line integrals and cancellation of short walks}\label{sec:lines}

In $W^k$ write $X=(X_0,\ldots,X_{k-1})$ and put $\pi_* X=X_{k-1}$. Directions are indexed by $t\in\ff_q$, with
\[
 v_t=(t^{k-1},\ldots,t,1),\qquad
 v_t e=(t^{k-1}e,\ldots,te,e)\quad(e\in W).
\]
The distinguished direction has $t=0$. Put
\[
 Z=zk\bin{N+k-3}{k-2},\qquad
 \cX_d=W^k\times\ff_q^Z,\qquad g_d=|\cX_d|=q^{kd+Z}.
\]
The last $Z$ entries are the integral coordinates. An affine copy of $W$ in direction $v_t$, called a line of type $t$, has the parametrization
\begin{equation}\label{eq:line}
 X(u)=(a_0,\ldots,a_{k-2},0)+v_tu,\qquad u\in W.
\end{equation}
For each step from $X(x)$ to $X(y)$ add to the integral coordinates the $z$-dimensional images under $F_d$ of the following $Z/z$ integrals,
\begin{equation}\label{eq:basis}
 \int \left(\prod_{j=0}^{k-2}X_j^{\alpha_j}\right)\dd X_i,
 \qquad |\alpha|=N-1,\quad 0\le i<k.
\end{equation}
For endpoints $U,V$ this means substituting $X=U+\xi(V-U)$, $\dd X_i=(V_i-U_i)\dd\xi$, and replacing $\xi^j\dd\xi$ by $1/(j+1)$. Products are in $\Sy W$. All denominators exist. The integrals negate on reversal, as follows by the substitution $\xi\mapsto1-\xi$ or by evaluating a formal antiderivative.

A subtlety is that an affine copy of $W$ has dimension $d$, so segment integrals of arbitrary forms need not be additive there. For the particular forms~\eqref{eq:basis} their restrictions to~\eqref{eq:line} are sums of terms $C u^j\dd u$ with fixed coefficients in the symmetric algebra. The integral of each such term is $C(y^{j+1}-x^{j+1})/(j+1)$. Thus the integrals do add along any sequence within this affine copy. For each $t$ they partition $\cX_d$ into lifted lines of $q^d$ points each. One fixes $a$ and the integral coordinates at $u=0$, and obtains every other point by integration. A step on a lifted line has increment $e=y-x$.

All the forms~\eqref{eq:basis} are unchanged by translation of $X_{k-1}$ alone. Thus the translations in this variable, leaving the integral coordinates fixed, preserve the lifted lines as a family, including their types.

\subsection{Which steps are allowed?}

Given $t$, choose any two linear forms $P,R$ on $\ff_q^k$ such that
\[
 P(v_t)=R(v_t)=1,\qquad \eta=P(v_0),\qquad \theta=R(v_0),
\]
and either $\eta\theta\ne0$ or $\eta=\theta=0$. The forms also act on $W^k$ by the same linear combinations, with values in $W$. Set $(\lambda,\mu)=(\theta,\eta)$ if $\eta\theta\ne0$, and $(\lambda,\mu)=(1,1)$ otherwise. Then both coefficients are nonzero and $\lambda P-\mu R$ annihilates $v_0$. In particular the form
\begin{equation}\label{eq:form}
  (\lambda P(X)-\mu R(X))^{N-1}\,\dd P(X)
\end{equation}
is a scalar linear combination of~\eqref{eq:basis}.

On the line~\eqref{eq:line} write $P(X(u))=A+u$ and $R(X(u))=B+u$. Here $A,B$ are scalar linear combinations of the entries of $a$. Let $T$ be the integral of
$(\lambda U-\mu V)^{N-1}\dd U$ around the following three segments in $W\oplus W$, in the indicated order,
\begin{equation}\label{eq:triangle}
 (A+x,B+x)\ \longrightarrow\ (A+y,B+y)\
 \longrightarrow\ (A+x,B+y)\ \longrightarrow\ (A+x,B+x).
\end{equation}
This is a homogeneous expression of degree $N$ in $x,y$ and the entries of $a$. The last segment contributes zero. After formally setting $a=0$ the integral becomes
\begin{equation}\label{eq:corner}
 (\lambda-\mu)^{N-1}\frac{y^N-x^N}{N}
 +\frac{(\lambda x-\mu y)^N-((\lambda-\mu)y)^N}{N\lambda}.
\end{equation}
The coefficient of $x^m y^m$ is $\bin{2m}{m}\lambda^m(-\mu)^m/(2m\lambda)$, which is nonzero by the characteristic assumption. This remains true on reversing the roles of $x,y$.

For fixed $a$ put the tests from~\eqref{eq:triangle} for all $t,P,R$ and both endpoint orders in one list. There are at most $2q^{2k+1}\le q^{2k+2}$ tests. Apply Lemma~\ref{lem:test} to this system of lists and use its map $F_d$ also in~\eqref{eq:basis}. A nonzero step of type $t$ is allowed if none of the tests \emph{of this type} vanishes under $F_d$. A zero step is always allowed. We thus get a symmetric rule on each lifted line. Translation of $X_{k-1}$ by $w$ sends each pair $(U,V)$ in~\eqref{eq:triangle} to $(U+\eta w,V+\theta w)$. Since $\lambda\eta=\mu\theta$, the rule is invariant under this translation as well. In particular no test depends on the integral coordinates.

\begin{lemma}\label{lem:cancel}
In a closed walk of length at most $2k-1$ in $\cX_d$ using allowed steps, the increments of the steps in each type sum to zero in $W$.
\end{lemma}
\begin{proof}
Ignore zero steps. If there are at most $k$ distinct types, the claim follows by projecting onto $W^k$ and using the Vandermonde determinant. Suppose there are at least $k+1$ types. We shall select a type $t$ occurring exactly once, choose a cyclic starting point, and construct $P,R$ killing respectively the directions before and after this step, with $P(v_t)=R(v_t)=1$.

Suppose type zero occurs at most once. Choose it if present, and otherwise take any singleton, which exists by the length bound. Rotate the walk so there are at most $k-1$ steps on either side. Use polynomials in the type parameter with roots precisely the distinct types on the respective sides, and normalize their values at $t$ to one. The degrees are at most $k-1$, so these are linear forms on $v_t$ evaluated as the parameter varies. We have $\eta=\theta=1$ when $t=0$ and $\eta\theta\ne0$ otherwise.

If type zero occurs at least twice, temporarily remove all steps of that type. At most $2k-3$ steps remain and there are at least $k$ different types. Choose a singleton and rotate so that there are at most $k-2$ remaining steps on each side. Use the same polynomial construction with an additional root at zero on both sides. The degrees are still at most $k-1$, and $\eta=\theta=0$. Restore the removed steps. Both forms annihilate them, so the required conditions hold in the original walk.

Let the chosen step go from $X(x)$ to $X(y)$ on its line. In the projection $(U,V)=(P(X),R(X))$ the steps after the chosen one keep $V$ constant, and the preceding steps keep $U$ constant. By closure the two runs meet at $(A+x,B+y)$. The integral over the run with $V$ fixed telescopes by the antiderivative $(\lambda U-\mu V)^N/(N\lambda)$. The run with $U$ fixed contributes zero. Thus the integral of~\eqref{eq:form} over the whole walk equals the test~\eqref{eq:triangle} for the chosen step. Closure in the integral coordinates forces this test to vanish under $F_d$, which contradicts the rule for a nonzero step.
\end{proof}

\section{An edge in a filtered orbit}\label{sec:base}
\subsection{A graph with two classes on each direction}
Assume from now on that the characteristic exceeds $\max\{N,r\}$.
For an integer $H\ge64$, put $Q=q^H$ and $Y_H=\ff_Q^r$.
Choose any surjective $\ff_q$-linear functional
$\lambda_H:\ff_Q\to\ff_q$. On the additive group $Y_H$ take the Cayley
graph $P_H$ with step set
\begin{equation}\label{eq:base}
 S_H=\{z'v(\tau):\ \tau\in\ff_Q^\times,\ \lambda_H(z')\in\{-1,1\}\},
 \qquad v(\tau)=(\tau,\tau^2,\ldots,\tau^r).
\end{equation}
Thus two vertices are adjacent precisely when their difference lies in $S_H$.
The step set is symmetric and omits zero. Every family of at most five
distinct directions is linearly independent over $\ff_Q$, by Vandermonde.
For a closed walk of length at most five, the coefficients $z'$ therefore
sum to zero in each direction. Applying $\lambda_H$ shows that the signs
in that direction sum to zero in the field and hence in the integers, since
the characteristic exceeds five. Each direction occurs an even number of times. Thus $P_H$ has odd girth at least seven.

For $w_0\in Y_H$ and $\tau\in\ff_Q^\times$ define two disjoint sets
\[
 C_i=\{w_0+z'v(\tau):\lambda_H(z')=i\},\qquad i=0,1 .
\]
Every point of $C_0$ is adjacent to every point of $C_1$.
The next estimate lets us select an edge between these sets even after imposing a list of tests.

\begin{lemma}\label{lem:var}
Take $w_0,\tau$ independently and uniformly in $Y_H$ and $\ff_Q^\times$, respectively. For $i\in\{0,1\}$ and every $U\subseteq Y_H$, put $\mu_U=|U|/(qQ^{r-1})$. Then
\[
 \E|U\cap C_i|=\mu_U,\qquad \Var |U\cap C_i|\le2r\mu_U .
\]
\end{lemma}
\begin{proof}
Put $K=\ker\lambda_H$ and choose $z_i$ with $\lambda_H(z_i)=i$. Conditional on $\tau$, the class $C_i$ is the translate of $Kv(\tau)$ by $w_0+z_i v(\tau)$. Its mean intersection size is $|U|(Q/q)/Q^r=\mu_U$, independent of $\tau$. Let $K^\perp$ be its annihilator under the absolute trace pairing on $\ff_Q$. Thus $|K^\perp|=q$. Write $\chi$ for the standard additive character of $\ff_Q$ given by the absolute trace, and $\widehat U(b)=\sum_{x\in U}\chi(-b\cdot x)$. Expanding the indicator of the random coset of $Kv(\tau)$ into characters and averaging over $w_0$ gives the variance
\[
 \left(\frac{Q/q}{Q^r}\right)^2
 \sum_{b\ne0}|\widehat U(b)|^2
       \Prob_\tau(b\cdot v(\tau)\in K^\perp).
\]
For $b\ne0$ this dot product is a nonconstant polynomial of degree at most $r$, so the probability is at most $r q/(Q-1)$. By Parseval, $\sum_b|\widehat U(b)|^2=Q^r|U|$, so the variance is at most $r\mu_U Q/(Q-1)\le2r\mu_U$.
\end{proof}

\subsection{Lists of restrictions}

A list $\cI$ consists of entries $(d,t,a)$ specifying a positive dimension $d$ satisfying~\eqref{eq:testpar}, a line type $t$ and an intercept vector $a$ as in~\eqref{eq:line}. The map $F_d$ of Lemma~\ref{lem:test} is fixed once for each dimension. The other parameters $m,\nu,h,q,\delta,s$ are common to all entries. To filter a graph $J$ on a set $U\subseteq V(J)$, assign a label in $\ff_q^d$ to each vertex of $U$ for each entry. Keep an edge of $J[U]$ if and only if its two labels for every entry give an allowed step on the specified line. Equal labels always pass. Repetitions of entries may carry different labellings.

Write $\alpha_{\cI}(J)$ for the largest size of a set $U$ for which \emph{some} choice of labellings leaves no edge. In particular $\alpha_\varnothing(J)=\alpha(J)$. Let $B_*$ be a positive integer satisfying
\begin{equation}\label{eq:listpar}
 B_*\delta<1,\qquad q\ge100r(B_*+1).
\end{equation}

\begin{lemma}\label{lem:label}
For every list of length $j\le B_*$,
\[
 \alpha_{\cI}(P_H)\le q^{(r-1+1/4)H+4hj}.
\]
\end{lemma}
\begin{proof}
Induct on $j$ and suppose that a larger set $U$ admits labellings that remove all edges. Then
$\mu_U>q^{H/4-1+4hj}\ge q^{H/8+4hj}$.
If $j>0$, each fibre of any one label has at most $q^{-4h}|U|$ points. Indeed the corresponding entry passes on that fibre, so the other $j-1$ entries remove all its edges and the induction hypothesis applies.

Choose the two classes as in Lemma~\ref{lem:var}. The probability that some $|U\cap C_i|$ is smaller than $\mu_U/2$ is at most $16r/\mu_U$ by Chebyshev's inequality. Fix an entry and a class. For each fibre $D$ of this labelling the mean of $|D\cap C_i|$ is at most $q^{-4h}\mu_U$. If $|D\cap C_i|\ge q^{-h}\mu_U/2$, the deviation is at least $q^{-h}\mu_U/4$. The variances summed over all fibres are at most $2r\mu_U$. Summing the resulting bounds over both classes and the $j$ entries, the total probability of failure is at most
\[
 \frac{16r+64rj q^{2h}}{\mu_U}<1 .
\]
For $j=0$ the second term vanishes. For $j\ge1$ use $2h\le4hj$, $H\ge64$ and~\eqref{eq:listpar}.

Fix classes for which no failure occurs. Choose one vertex of $U\cap C_0$ and one of $U\cap C_1$ independently and uniformly. These vertices are adjacent. For each entry their labels are independent, each with largest atom at most $q^{-h}$. Lemma~\ref{lem:test} and a union bound show that the edge is removed with probability at most $j\delta<1$. This contradicts the assumed labellings.
\end{proof}

\section{An averaging lemma for projections}\label{sec:proj}

We adapt the projection argument of Ma, Mubayi and Yang~\cite[Lemma~6.1 and Claims~6.2--6.3]{MMY} to our parameters.
\begin{lemma}\label{lem:project}
Let $Y$ have positive dimension $b$ over $\ff_q$. Let $\rho\ge2$ be a power of the characteristic, and suppose that
\begin{equation}\label{eq:projpar}
 2(b+d)b\rho\le q .
\end{equation}
There are linear maps $L_t:W\to Y$, indexed by $t\in\ff_q^\times$, such that for every $E\subseteq W\oplus Y$ with $|E|\le\rho^b$,
\begin{equation}\label{eq:avg}
 \frac1{q-1}\sum_{t\ne0}|\{y+L_te:(e,y)\in E\}|\ge |E|/3 .
\end{equation}

\end{lemma}
\begin{proof}
Put $D=b+d$ and identify the domain with the vector space of polynomials of degree below $D$. Fix an irreducible polynomial $G$ of degree $D$ over $\ff_q$. For an input polynomial $f$ let $f_i$ be the representative of $f^{\rho^i}$ modulo $G$ of degree below $D$, and set $\phi(z)=z^\rho$ on $\ff_q$. Consider the linear maps
\[
 \Phi_t(f)=(\phi^{-i}(f_i(t)))_{0\le i<b},\qquad t\in\ff_q .
\]
These maps are $\ff_q$-linear because $\phi^{-i}$ cancels the Frobenius action on scalars. For any set of $u$ distinct inputs with $1\le u\le\rho^b$, form a square matrix over $\ff_q[X]$ with columns indexed by these inputs and rows indexed by $0\le j<u$. With $j=\sum_{i<b}j_i\rho^i$ in base $\rho$, the entry is $\prod_{i<b} f_i(X)^{j_i}$. Modulo $G$ this is $f^j$. Hence the determinant is nonzero by Vandermonde, and has degree at most $uDb\rho$.

At $t$, columns with a common $\Phi_t$-image agree after evaluation. Subtracting one column in each class from the others gives at least $u-|\operatorname{im}_E \Phi_t|$ factors of $X-t$ in the determinant, where $E$ is the set of $u$ inputs. Summing over $t$ and using~\eqref{eq:projpar} gives an average image size of at least $u/2$.

We can choose a common $b$-space $V$ in the domain with $\Phi_t(V)=\operatorname{im}\Phi_t$ for every $t$. Starting with the zero subspace, choose each new vector outside the preimages of the present images for the maps that have yet to reach full image. These are at most $q$ proper subspaces. Their union has size at most $1+q(q^{D-1}-1)<q^D$, since they share the zero vector. After at most $b$ steps all images are full, and we can extend to dimension $b$ if needed.

Choose a linear isomorphism $J$ from $W\oplus Y$ to the polynomial space taking $Y$ to $V$. Write $\Phi_t J(e,y)=D_t e+A_t y$. Since $\operatorname{im}D_t\subseteq\operatorname{im} A_t$, choose $L_t$ with $A_t L_t=D_t$. The image under $y+L_t e$ has size at least that under $\Phi_t J$. Apply the preceding estimate to $J(E)$ and remove $t=0$ to get~\eqref{eq:avg}, since $(q/2-1)/(q-1)\ge1/3$ for $q\ge4$.
\end{proof}

\section{Adding a batch of coordinates}\label{sec:batch}

Let the old graph $J$ have odd girth at least $2k+1$ and a free action of $Y_H$ by automorphisms $T_y$. Thus $T_y T_{y'}=T_{y+y'}$, and a fixed point of $T_y$ implies $y=0$. Initially $J=P_H$ with its translation action. Choose a batch size $B$ and dimension $d$. Assume the hypotheses of Lemmas~\ref{lem:test} and~\ref{lem:project} with $Y=Y_H$ and $b=rH$. Use the maps $L_t$ supplied by the latter lemma. The new graph has vertex set
\[
 \cX_d^B\times V(J).
\]
Write vertices as $(c,x)$, with $c=(c_1,\ldots,c_B)$. A pair $c_i,c_i'$ on one lifted line has increment $e_i=\pi_*(c_i')-\pi_*(c_i)$, where $\pi_*$ ignores the integral coordinates. We add the following kinds of edges.

\paragraph{Ordinary edges.}
Choose a type $t_i\ne0$ in each coordinate. Require an allowed step of that type from $c_i$ to $c_i'$ for every $i$. For each edge $xy$ of $J$, join
\begin{equation}\label{eq:old}
 (c,x)\qquad\text{to}\qquad
 (c',T_{-\zeta}y),\qquad \zeta=\sum_{i=1}^B L_{t_i}e_i .
\end{equation}
This includes the case that all $e_i=0$. A nonzero step determines its type uniquely from the difference in $W^k$ and a zero step contributes nothing to $\zeta$.

\paragraph{Special edges.}
In a complete batch we have $Bd=2rH$, and fix a linear identification $W^B=Y_{2H}$. Require an allowed step of type zero in every coordinate, with $e=(e_1,\ldots,e_B)\in S_{2H}$ from~\eqref{eq:base}. Join
\begin{equation}\label{eq:new}
 (c,x)\qquad\text{to}\qquad(c',x).
\end{equation}
A final incomplete batch uses only ordinary edges. Both definitions are symmetric on reversal. A special edge has a nonzero increment of type zero somewhere, so the two definitions are disjoint.

\begin{lemma}\label{lem:odd}
The new graph has odd girth at least $2k+1$.
\end{lemma}
\begin{proof}
Consider any closed walk of length at most $2k-1$. By Lemma~\ref{lem:cancel}, in each coordinate the increments of each type sum to zero. Thus the steps on special edges sum to zero in $Y_{2H}$, so their number is even by the odd girth of $P_{2H}$. The corrections $\zeta$ on the ordinary edges likewise sum to zero by linearity. Start their cumulative sum at zero and add $\zeta$ when traversing~\eqref{eq:old} in the displayed direction, using the reversed description when traversing backwards. Translating each old vertex by the cumulative sum at its position gives a closed walk in $J$ in which special steps stay put and ordinary steps traverse edges. The number of ordinary steps is even as well.
\end{proof}

\paragraph{The new action.}
In a complete batch the next translation group is $Y_{2H}=W^B$. It translates the $X_{k-1}$ coordinates and fixes everything else. It acts freely by automorphisms, by the translation invariance in Section~\ref{sec:lines} and invariance of all increments. We need a bound for one orbit under this action.

\begin{lemma}\label{lem:orbit}
Suppose a set in the new graph of a complete batch has labellings for a list of length $j$ that remove every edge, where $j+B\le B_*$. Under~\eqref{eq:listpar} each orbit of the new action meets this set in at most
\begin{equation}\label{eq:orbit}
 q^{ZB+(r-1+1/4)2H+4h(j+B)}
\end{equation}
vertices.
\end{lemma}
\begin{proof}
On the orbit, only the $X_{k-1}$ coordinates vary. Write $u_i=X_{k-1}(c_i)$, so $u=(u_1,\ldots,u_B)\in Y_{2H}$. Distinct points cannot have an ordinary edge. For a type-zero step in a coordinate, $X_0,\ldots,X_{k-2}$ are constant. The required changes to the integral coordinates are linear functions of $u_i'-u_i$. Partition the orbit according to the combined values of these functions on $u$, with at most $q^{ZB}$ parts. Within each part the required changes vanish, so all type-zero line conditions hold. The allowed-step tests are exactly $B$ entries of restrictions with labels $u_i$ and type zero. Their intercept vectors are constant throughout the orbit. Consequently the filtered graph within a part agrees with the corresponding filtered graph in $P_{2H}$ with $j+B$ entries. Apply Lemma~\ref{lem:label} in each part.
\end{proof}

\subsection{Projecting one coordinate}

Let $J_i$ be the graph obtained by using only the ordinary rule on the first $i$ coordinates, with $J_0=J$. Adding special edges can only shrink the family of sets left edgeless by fixed labellings. Hence the new graph $J'$ satisfies $\alpha_{\cI}(J')\le\alpha_{\cI}(J_B)$.

Assume that every set in $J$ admitting labellings for $\cI$ that remove all edges meets each $Y_H$-orbit in at most $A_H$ points. If
\begin{equation}\label{eq:capacity}
 g_d A_H\le \rho^{rH},
\end{equation}
then for $1\le i\le B$ we claim that
\begin{equation}\label{eq:step}
 \alpha_{\cI}(J_i)\le
 \frac{3g_d}{q^d}\max_{\mathfrak a}\alpha_{\cI\cup\{\mathfrak a\}}(J_{i-1}),
\end{equation}
where $\mathfrak a$ ranges over entries of dimension $d$, and the union appends one entry to the list.

Take a witnessing set $U$ with its labellings in $J_i$. Write vertices as $(w,c,x)$ with $w$ denoting the first $i-1$ coordinates. For fixed $w,c$ the slice lies in a copy of $J$, since all increments there are zero. Its vertices in any one old orbit therefore number at most $A_H$. Fix $t\ne0$ and restrict $c$ to a lifted line of type $t$. On this line project by
\begin{equation}\label{eq:map}
 (w,c,x)\longmapsto (w,T_{L_t\pi_*(c)}x).
\end{equation}
Choose one representative for each image. Give it the inherited labels and the new label $\pi_*(c)$ for the entry specified by the line. Any edge between the images that passes all these tests would lift to an edge between the representatives. Indeed the new test allows the last step, and the difference of the two translations in~\eqref{eq:map} exactly cancels the last correction in~\eqref{eq:old}. More explicitly, let $u=\pi_*(c)$, $v=\pi_*(c')$, and let $\xi$ be the correction from the first $i-1$ coordinates. For the two old vertices $x,x'$ we have
\[
 T_{L_tu}x\sim_J T_{\xi+L_tv}x'
 \quad\Longleftrightarrow\quad
 x\sim_J T_{\xi+L_t(v-u)}x'.
\]
All other tests are inherited. Hence the number of images on this line is at most the maximum in~\eqref{eq:step}.

It remains to lower-bound the number of distinct images summed over lines. Fix $w$ and an orbit in $J$. Identify its points with $y\in Y_H$ using a fixed origin. Record each occurrence in $U$ as the pair $(\pi_*(c),y)$ with multiplicity. There are at most $g_d A_H$ occurrences in this slice. Let $E_j$ consist of the pairs of multiplicity at least $j$, for $j\ge1$. A pair has its occurrences on distinct lifted lines of type $t$, since the line parameter determines the point on the line. Thus any image $y+L_t e$ of a pair $(e,y)\in E_j$ occurs on at least $j$ lines. For any image, its largest such $j$ is the number of sets $E_j$ whose images contain it. Consequently the number of images counted separately on the lines is at least
\[
 \sum_{j\ge1}|\{y+L_t e:(e,y)\in E_j\}|.
\]
Averaging over $t\ne0$ gives at least one third of the number of occurrences by~\eqref{eq:capacity} and~\eqref{eq:avg}. The images for different $w$ and different old orbits are disjoint. Summing and then choosing a type yields at least $|U|/3$ images counted separately on the $g_d/q^d$ lines. This proves~\eqref{eq:step}.

\section{Scales and proof of Theorem~\ref{th:upper}}\label{sec:finish}

\subsection{Choice of parameters}

Take $n$ sufficiently large, put $U=\lceil\log_2 n\rceil$ and $V=\lceil\log_2 U\rceil$, and set
\[
 s=U^{15},\qquad \delta=U^{-10},\qquad m=\nu=10V .
\]
Then $\bin{2m-1}{m}\ge 4^m/(4m)\ge U^{15}$, as required in Section~\ref{sec:filter}.
Choose a prime $U^{40}\le p\le 2U^{40}$ by Bertrand's postulate, and put $q=p^{48}$ and $\rho=p^{47}$. The characteristic exceeds $\max\{2m,6\}$. Condition~\eqref{eq:testpar} holds for $1\le d\le U$ because $\delta s=U^5$ and $q\ge U^{1920}$. For each such $d$ fix a map from Lemma~\ref{lem:test} for the tests in Section~\ref{sec:lines}. The dimensions are
\[
 h=2m+13,\qquad z=14,\qquad Z=zk\bin{2m+k-3}{k-2}=84m .
\]
Take $R=300$, $B=2rR=3600$, and $B_*=B(V+3)$. These satisfy~\eqref{eq:listpar}. Let $H_0$ be the least multiple of $R$ at least $10^4 B_*(Z+h+1)$, and let $H_j=2^jH_0$. Since $B_*,Z,h$ are all $O(V)$ and $\log q=O(V)$, we have
\begin{equation}\label{eq:cost}
 (H_0+ZB_*)\log q=O(V^3)=O((\log\log n)^3)=o(\log n).
\end{equation}

\subsection{Building a graph on exactly \texorpdfstring{$n$}{n} vertices}

First compute the schedule, and construct only the batches that fit. Start with $P_{H_0}$. For complete batch $j\ge1$ take $d_j=H_{j-1}/R$ in each of the $B$ coordinates. Thus $Bd_j=2rH_{j-1}$. After $j$ complete batches the order is $q^{M_j}$, where
\begin{equation}\label{eq:scales}
 M_j=rH_0+B\sum_{i=1}^j(kd_i+Z)=rH_0+2kr(H_j-H_0)+BZj .
\end{equation}
Let $J$ be the largest index with $M_J\le\log_q n$. The index $0$ is feasible by~\eqref{eq:cost}, and $2^J\le H_J\le M_J\le U$ gives $J\le V$. Use a final batch of ordinary edges only, of the largest integer dimension $1\le d\le H_J/R$ for which $M'=M_J+B(kd+Z)\le\log_q n$. If no such dimension exists, use $M'=M_J$ and omit this batch. In either case
\begin{equation}\label{eq:gap}
 0\le\log_q n-M'<B(k+Z).
\end{equation}
Indeed the full dimension $H_J/R$ would give $M_{J+1}>\log_q n$. Increasing a positive dimension by one would cost $Bk$, and starting a batch at dimension one costs $B(k+Z)$.

In every batch we have $H\le U$, $d\le H/R$ and $b=rH$. Consequently $2(b+d)b\le84U^2\le p=q/\rho$, proving~\eqref{eq:projpar}. The construction gives a graph $G'$ of order $n'=q^{M'}$. Take $\lceil n/n'\rceil$ disjoint copies of $G'$ and truncate the last to obtain $G$ of order $n$. Lemma~\ref{lem:odd} and the construction of $P_{H_0}$ exclude triangles and five-cycles.

\subsection{Bounding the independence number}

Start with the empty list and undo the batches in reverse order. Each coordinate removed appends one entry. Even with the temporary $B$ entries of Lemma~\ref{lem:orbit}, the length never exceeds $B(J+2)\le B_*$. At each batch the old graph is either the initial $P_{H_0}$ or the result of a complete batch. Lemmas~\ref{lem:label} and~\ref{lem:orbit} therefore give the common orbit bound
\[
 A_H=q^{(r-1+1/4)H+ZB+4hB_*}.
\]
This bound holds for every filtered independent set in the old graph, uniformly over all lists and labellings encountered within the batch. To check~\eqref{eq:capacity}, note that
\begin{align*}
 \log_q(g_d A_H)
 &\le (r-3/4)H+kH/R+Z(B+1)+4hB_*\\
 &\le (r-1/8)H=\log_q(\rho^{rH}).
\end{align*}
Here $k/R=1/100$, $Z(B+1)+4hB_*\le 4B_*(Z+h+1)\le H/2500$ and $r=6$.

Let $D_1,\ldots,D_a$ be the dimensions of the removed coordinates, counted with multiplicity. Then $a\le B_*$ and $M'-M_0=\sum_i(3D_i+Z)$. At the initial graph bound any filtered independent set by its order $q^{M_0}$. Iterating~\eqref{eq:step} and using $\lceil n/n'\rceil\le 2n/n'$ gives
\begin{align*}
 \alpha(G)&\le \lceil n/n'\rceil q^{M_0}\prod_{i=1}^a 3q^{2D_i+Z}\\
 &\le 2n^{2/3}3^a q^{(\log_q n-M'+M_0+Za)/3}\\
 &\le n^{2/3}\exp\!\bigl(O((\log\log n)^3)\bigr).
\end{align*}
The last line follows from~\eqref{eq:gap}, $M_0=rH_0$ and~\eqref{eq:cost}.
This proves Theorem~\ref{th:upper}.\hfill$\square$

\clearpage
\section*{Comparison with the formal proof}

The \href{https://github.com/htchen2025/ramsey-c5-lean}{companion Lean~4 project} proves Theorem~\ref{th:ramsey} by specializing a more general result. Here we describe how the statements correspond and where the proofs differ.

\paragraph{The graph property.}
The formalization represents an $n$-vertex graph by a symmetric irreflexive relation on $\{0,\ldots,n-1\}$. One alternative is a list of five distinct vertices with edges between consecutive vertices and from the last to the first. The other is an injection of a $t$-element set whose distinct images are pairwise nonadjacent. In particular, the first alternative imposes no conditions on the possible chords. The formalization proves that the Ramsey number is the least $n$ for which this disjunction holds for every such relation.

\paragraph{The route through a larger family of targets.}
At $k=3$ the construction in the formal proof gives constants $A_*,c_*>0$. For all sufficiently large $n$ it gives a graph of odd girth at least seven with the following property. For every nonempty vertex set $X$, write
\[
 u=\log\bigl(|X|/n^{2/3}\bigr).
\]
If $u\ge A_*(\log\log n)^3$, the induced graph on $X$ contains every nonempty graph of odd girth at least seven on at most $c_*u$ vertices as an induced subgraph. In particular, if $c_*u\ge2$ one can take a single edge. For sufficiently large $n$ the first inequality implies the second. Thus every independent set has size below $n^{2/3}\exp(A_*(\log\log n)^3)$.

The proof in this paper pursues just the single edge. This permits the two classes in Section~\ref{sec:base} and the iteration back to the initial graph in Section~\ref{sec:finish}. The two arguments establish the same Ramsey bound. These simplifications have not been separately formalized.

\paragraph{Reproducibility.}
The file \texttt{Focused.lean} uses Lean~4.37.1 and Mathlib v4.37.1.
In the namespace \texttt{OddGirth.CycleLower}, the declaration
\texttt{rC5\_isLeast} establishes minimality and
\texttt{ramsey\_C5\_lower} gives the bound with the quantifiers of Theorem~\ref{th:ramsey}.
The repository includes a record of the axiom check and kernel replay.

\section*{Use of generative AI}
OpenAI's ChatGPT and Codex were used extensively to develop the construction and arguments, write the Lean formalization, search for related work, and draft and revise the text.

\end{document}